\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[a4paper,top=25mm,bottom=25mm,left=27mm,right=27mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage{xcolor}
\definecolor{link}{HTML}{154E61}
\usepackage[unicode,bookmarksopen=false,hypertexnames=false]{hyperref}
\hypersetup{colorlinks=true,urlcolor=link,linkcolor=link,citecolor=link,pdfauthor={Zhennuo Xiang},
pdftitle={Almost transitive norms with Kalton's property (M)}}
\newcommand{\R}{\mathbb R}
\newcommand{\U}{\mathcal U}
\newcommand{\Iso}{\operatorname{Iso}}
\newcommand{\ran}{\operatorname{ran}}

\newcommand{\bbE}{\mathbb E}
\newcommand{\eps}{\varepsilon}

\newcommand{\fix}{\operatorname{Fix}}
\newcommand{\B}{\mathcal B}
\newcommand{\K}{\mathcal K}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\title[Almost transitive norms with property (M)]{Almost transitive norms with Kalton's property (M)}
\author{Zhennuo Xiang}
\address{Central University of Finance and Economics}
\email{zhennuoxiang@gmail.com}
\date{}
\begin{document}
\begin{abstract}
We prove that every reflexive real Banach space whose norm is almost transitive and has Kalton's property (M) is linearly isometric to a Hilbert space. The conclusion also holds if reflexivity is replaced by the absence of an isomorphic copy of $\ell_1$. In particular, an almost transitive real Banach space has an inner product norm whenever its compact operators form an $M$-ideal in the bounded operators. In the infinite-dimensional separable reflexive case, we show that the diagonal projection in an ultrapower has an isometric conjugate with which it does not commute. The two projections yield an isometric reflection on the original space.
\end{abstract}
\maketitle
\allowdisplaybreaks[1]
\interfootnotelinepenalty=10000
\clubpenalty=9500
\widowpenalty=9500
\displaywidowpenalty=9500
\raggedbottom
\setlength{\emergencystretch}{2em}
\section{Introduction}

All spaces and operators are real. Write $S_X$ for the unit sphere of a Banach space $X$, and $\Iso(X)$ for its group of surjective linear isometries. The norm is \emph{almost transitive} if for all $x,y\in S_X$ and $\eps>0$ there is $T\in\Iso(X)$ such that $\|Tx-y\|<\eps$. It is \emph{transitive} if one can always achieve $Tx=y$. Mazur's rotations problem asks whether a separable Banach space with a transitive norm must be isometric to a Hilbert space. Almost transitivity alone allows, for instance, the spaces $L_p[0,1]$ for $1\le p<\infty$.

In his study of $M$-ideals of compact operators, Kalton \cite{K} introduced the following condition on the norm. Whenever $z_n\rightharpoonup0$ and $\|x\|=\|y\|$, one has
\begin{equation}\tag{M}\label{M}
 \limsup_n\|x+z_n\|=\limsup_n\|y+z_n\|.
\end{equation}
Cabello S\'anchez, Ferenczi and Randrianantoanina \cite[Question 5.13]{CFR} ask whether Hilbert spaces are the only almost transitive spaces with property~\eqref{M}. Their discussion in \cite[Section 2.2, comment (4)]{CFR} explains the connection with results of Kalton and Werner \cite{KW} and Dilworth and Randrianantoanina \cite{DR} for more specific asymptotic norms. We obtain the following answer in the reflexive case.

\begin{thm}\label{main}
Let $X$ be a reflexive real Banach space. If the norm of $X$ is almost transitive and has property~\eqref{M}, then $X$ is linearly isometric to a Hilbert space.
\end{thm}

In fact, a counterexample to Question 5.13 over the reals would have to contain an isomorphic copy of $\ell_1$. For a separable space this follows from \cite[Lemma 3.5]{KW} and the regularity of almost transitive norms. We give the reduction, including the nonseparable case, in Section~\ref{prelim}. An operator-theoretic consequence is that if $X$ is almost transitive and $\K(X)$ is an $M$-ideal in $\B(X)$, then $X$ is Hilbertian with its given norm.

Two recent approaches use other hypotheses on the norm. Hughes \cite{Hu} studies microtransitivity, which controls the operator norm distance of a transporting isometry from the identity. Yu \cite{Yu1,Yu2,Yu3} studies approximation of the squared norm on finite-codimensional subspaces by suprema of quadratic forms. Our argument uses the equal-length identity \eqref{M} directly.

The argument starts with the standard passage from almost transitivity to transitivity in an ultrapower \cite[Section 1.8]{CFR}. In the reflexive separable case the weak ultralimit is a projection $P$ onto the diagonal copy $E$ of $X$. By \eqref{M}, fixing the component in $\ker P$ leaves a function of the length of the component in $E$. This is the condition in \cite[Definition 3.1]{DR}, related to Rosenthal's theory of well-embedded Hilbert subspaces \cite[p.~430 and Proposition 1.11]{R}. Here the range of $P$ has no given inner product.

We compare $P$ with its isometric conjugates. For two projections that do not commute, we construct a line in $E$ across which the sign can be changed independently of a complementary hyperplane. This is the step needed to apply the reflection theorem of Skorik and Zaidenberg \cite{SZ}, also covered by the norm-one hyperplane theorem of Randrianantoanina \cite{Ra}. We include a short argument for the final passage to an inner product. The other possibility, pairwise commutation, is ruled out by splitting one vector into smaller pieces and prescribing the weak limit of their signed sums. The two arguments appear in Sections~\ref{noncomm} and~\ref{comm}, respectively.
\section{Reduction to a projection on an ultrapower}\label{prelim}

To prove the parallelogram identity it suffices to work in separable almost transitive subspaces. Indeed, start with the closed span of two prescribed vectors. At each stage choose a countable dense subset of the current unit sphere and, for each ordered pair in this subset and each positive integer $n$, select an isometry of $X$ carrying the first point within $1/n$ of the second. Adjoin the images of the current subspace under all isometries chosen so far and their inverses, and take the closed span. The closure of the union is separable, is invariant under the selected isometries and their inverses, and has almost transitive norm by approximation. Reflexivity, the exclusion of $\ell_1$, and \eqref{M} each pass to closed subspaces. In finite dimension, the isometry group is compact. Averaging an inner product over this group gives an invariant quadratic form, constant on the unit sphere by almost transitivity. Rescaling gives the norm squared.

\subsection*{Regularity and two consequences}
We recall the regularity argument for an almost transitive norm when $X^*$ is separable, cf.\ \cite{CS}. Fix $\eta>0$. Cover $B_{X^*}$ by countably many weak-star compact sets $K_i$ of norm diameter at most $2\eta$, using nonempty intersections with closed norm balls of radius $\eta$. The sets
\[
 A_i=\{x\in X:\textstyle\max_{f\in K_i} f(x)=\|x\|\}
\]
are closed and cover $X$. By Baire's theorem and positive homogeneity, some $A_i$ contains $u+r B_X$ with $\|u\|=1$ and $r>0$. For $\|z\|\le r$ take $f_\pm\in K_i$ norming $u\pm z$. Then
\[
 \|u+z\|+\|u-z\|-2\le(f_+-f_-)(z)\le 2\eta\|z\|.
\]
By almost transitivity the estimate holds at every unit vector with the same $r$. Thus $X$ is uniformly smooth, so $X^*$ is uniformly convex and $X$ is reflexive. Every unit functional now attains its norm. Uniqueness and norm continuity of the norming functional on $S_X$ show that the adjoint isometries act almost transitively on $S_{X^*}$. If $X$ is separable, applying the argument to $X^*$ yields uniform convexity of $X$ as well.

\begin{cor}\label{noone}
Suppose that $X$ has an almost transitive norm satisfying \eqref{M} and contains no isomorphic copy of $\ell_1$. Then $X$ is linearly isometric to a Hilbert space.
\end{cor}
\begin{proof}
Reduce to the separable case as above. Kalton and Werner \cite[Lemma 3.5]{KW} give separability of $X^*$. Hence $X$ is reflexive by the preceding argument, and Theorem~\ref{main} applies.
\end{proof}
\begin{cor}\label{ideal}
Let $X$ have an almost transitive norm. If the compact operators $\K(X)$ form an $M$-ideal in the bounded operators $\B(X)$, then the norm of $X$ is induced by an inner product.
\end{cor}
\begin{proof}
The finite-dimensional case was settled above. In infinite dimension, \cite[Theorem VI.4.17 and Proposition VI.4.6]{HWW} give \eqref{M} and the coincidence of the weak-star and norm topologies on $S_{X^*}$. Let $D$ be a separable closed subspace of $X$. If $g_n\to g$ weak-star in $S_{D^*}$, extend each $g_n$ to $f_n\in S_{X^*}$ by Hahn--Banach. Every subsequence of $(f_n)$ has a weak-star convergent subnet in $B_{X^*}$. Its limit extends $g$, hence has norm one. The subnet therefore converges in norm. Restriction shows that $\|g_n-g\|\to0$, since otherwise a subsequence would stay a positive distance from $g$. As $B_{D^*}$ is weak-star compact metrizable, $S_{D^*}$ is norm separable and so is $D^*$. This excludes an isomorphic copy of $\ell_1$ in $X$. Apply Corollary~\ref{noone}.
\end{proof}

\subsection*{The diagonal projection}
For the proof of Theorem~\ref{main}, we may now suppose that $X$ is infinite dimensional, separable and reflexive. Its dual is separable, so both regularity conclusions apply. Fix a free ultrafilter $\U$ on $\mathbb N$. Put $Y=X^\U$, the space of bounded sequences modulo sequences with norm tending to zero along $\U$, with $\|[x_n]\|=\lim_{\U}\|x_n\|$. Uniform convexity and uniform smoothness pass to $Y$ by taking ultralimits of their defining inequalities. For uniform convexity, normalize representatives of unit vectors and halve the separation threshold. The space $Y$ is transitive, since normalized representatives of two unit vectors can be matched to within $1/n$ by isometries in the $n$th coordinate, whose inverses induce the inverse isometry.

Identify $X$ with the diagonal subspace $E$ of $Y$. By weak compactness,
\[
       P[x_n]=\mathrm{w}\text{-}\lim_{\U}x_n
\]
defines a contractive linear projection onto $E$. Its kernel contains a unit vector. Indeed, choose unit vectors in the common kernels of the first $n$ members of a dense sequence in $X^*$. They form a weakly null sequence.

The property of a projection $P$ with range $E$ used below is
\begin{equation}\tag{R}\label{radial}
 \|e+z\|=\|e'+z\|
 \quad(e,e'\in E,\ \|e\|=\|e'\|,\ z\in\ker P).
\end{equation}
It holds for the diagonal projection. Given $z=[z_n]\in\ker P$, pass to a subsequence along which $z_n$ converges weakly to zero and the two sequences of norms tend to their respective ultralimits. This is possible by metrizability of the weak topology on bounded sets, taking finite intersections in $\U$ at each step. Apply \eqref{M} to this subsequence. Conversely, if \eqref{M} fails, a subsequence of a witnessing weakly null sequence gives two distinct ordinary limits and hence violates \eqref{radial}.

By \eqref{radial}, $I-2P$ is an isometry, and any isometry of $E$ extends by the identity on $\ker P$. Every isometric conjugate $T^{-1}PT$ has \eqref{radial} with respect to its own range and kernel.
\section{An isometric reflection from two projections}\label{noncomm}

In this section $Y$ is a real uniformly convex, uniformly smooth Banach space. Write $J(y)=D(\|\cdot\|^2/2)(y)$, with $J(0)=0$. Thus $J$ is norm continuous, $J(ty)=tJ(y)$ for real $t$, and $J(y)y=\|y\|^2=\|J(y)\|^2$. We use $J(y)d$ for evaluation at $d$.

\begin{lem}\label{support}
Suppose that $L$ is a nonzero projection satisfying \eqref{radial}, with range $G$. For $z\in\ker L$ and $q\in G$ put $r=\|q\|$. There exist $a(z,r)>0$ and $b(z,r)\in Y^*$ such that
\begin{equation}\label{supporteq}
 J(z+q)=b(z,r)+a(z,r)J(q),\qquad b(z,r)|_G=0 .
\end{equation}
The coefficients depend on $q$ only through $r$, and $a(-z,r)=a(z,r)$. For fixed $z$ the norm $\|z+q\|$ is strictly increasing in $r$.
\end{lem}
\begin{proof}
Fix $u\in S_G$. The function $\phi_z(t)=\tfrac12\|z+tu\|^2$ is even and strictly convex, and $\phi_{-z}=\phi_z$. Thus $\phi_z'(r)>0$ for $r>0$. Differentiation in $G$ gives $a(z,r)=\phi_z'(r)/r$ when $r>0$. For $r=0$ the derivative in $G$ is zero and we set $a(z,0)=1$. By \eqref{radial}, $J(q)$ vanishes on $\ker L$, since $q+w$ and $q-w$ have equal norm there. On $\ker L$ the derivative of $\tfrac12\|z+q\|^2$ in $z$ is independent of the choice of $q$ of length $r$. Composing that derivative with $I-L$ gives $b(z,r)$.
\end{proof}

Let $P,Q$ satisfy \eqref{radial} and have ranges $E,F$, respectively. Set
\[
 H=E\cap F,\quad D=PQ|_E,\quad C=I_E-D .
\]
\begin{lem}\label{overlap}
The subspace $H+CE$ is dense in $E$. If $PQ\ne QP$, there exist $x_0\in E$ and $p\in F$ with
\begin{equation}\label{common}
             v=Cx_0=Pp\ne0 .
\end{equation}
\end{lem}
\begin{proof}
Both projections are contractive since their associated sign changes are isometries. If a contractive projection preserves the norm of a vector, it fixes the vector, by applying strict convexity to the midpoint of the vector and its image. Hence $\fix D=H$. If $f\in E^*$ annihilates $H+CE$ and has norm one, then $fD=f$. Reflexivity gives $u\in S_E$ with $f(u)=1$. Since $f(Du)=1$, strict convexity gives $Du=u$, contrary to $f|_H=0$. Hahn--Banach proves density.
If $PF\subset H$, take $e\in E$ and put $d=Qe-PQe\in F\cap\ker P$. Lemma~\ref{support} gives $J(d)|_E=0$ and $J(d)Q=J(d)$. Hence $\|d\|^2=J(d)(e-PQe)=0$. It follows that $QE\subset H$. Now $(PQ-QP)y\in H$ for every $y$, and $J(h)(PQ-QP)y=0$ for every $h\in H$, since $J(h)P=J(h)Q=J(h)$. Taking $h=(PQ-QP)y$ gives commutation. Otherwise take $q\in F$ with $x_0=Pq\notin H$ and set $p=q-Qx_0$. Then $Pp=Cx_0\ne0$.
\end{proof}

The point of \eqref{common} is that $v$ is the $P$-image of a vector in $\ker Q$ and also of a vector in $F$. Comparing these two lifts eliminates the part of the derivative that depends on the kernel of $Q$.

\begin{lem}\label{transfer}
Assume \eqref{common}. For $d\in E$ with $J(v)d=0$ and $h\in H$ one has
\begin{equation}\label{pair}
 \|h+p\|=\|h-p\|,\qquad J(h+p)d=J(h-p)d .
\end{equation}
Consequently, for $y\in E\cap\ker J(v)$, $y\ne0$, and $t\in\R$,
\begin{equation}\label{tangent}
 J(y)d=0\quad\Longrightarrow\quad J(y+tv)d=0 .
\end{equation}
\end{lem}
\begin{proof}
Write $z=(I-Q)x_0$, so $Pz=v$. The two vectors $z+h$ and $z-h$ have the same norm by \eqref{radial} for $Q$. Their components in $\ker P$ coincide. Strict increase in Lemma~\ref{support} therefore gives $\|v+h\|=\|v-h\|$. The components in $\ker P$ of $h\pm p$ are opposite, so $\|h+p\|=\|h-p\|$.

Put $s=\|h\|/\|p\|$. By \eqref{supporteq} for $P$, both $J(sp)d$ and $J(z+sp)d$ vanish, because $P(sp)=sv$ and $P(z+sp)=(1+s)v$. Now use \eqref{supporteq} for $Q$ with the same $z$ and the three vectors $sp,h,-h$ of equal length. The first choice gives $b(z,\|h\|)d=0$. Adding the other two identities gives
\[
                   J(z+h)d+J(z-h)d=0 .
\]
Return to $P$. The coefficient $a$ for $z+h$ and $z-h$ is the same, since the kernel components and the projected lengths agree. Thus $J(v+h)d+J(v-h)d=0$. For $h+p$ and $h-p$ the two coefficients again agree, now by evenness in the kernel component. Using oddness of $J$ gives the second equality in \eqref{pair}.

For any $x\in E$, apply \eqref{supporteq} for $Q$ with kernel component $(I-Q)x$ and the two choices $h+p,h-p$. By \eqref{pair} the resulting functionals have equal values at $d$. Projecting by $P$ yields
\[
    a_+J(Cx+h+v)d=a_-J(Cx+h-v)d,\qquad a_+,a_->0 .
\]
These last two coefficients need not coincide. We only use simultaneous vanishing. For $t\ne0$, replace $(x_0,p,v)$ by $(t x_0/2,t p/2,t v/2)$ and take the midpoint $Cx+h=y+tv/2$. This gives the implication for every $y\in H+CE$, whether or not $J(v)y=0$.

Finally let $0\ne y\in E\cap\ker J(v)$ with $J(y)d=0$. Take $y_n\in H+CE$ tending to $y$. For all sufficiently large $n$ put
\[
     d_n=d-\frac{J(y_n)d}{J(y_n)y}\,y .
\]
The denominator tends to $\|y\|^2$, $d_n\to d$, and $J(v)d_n=J(y_n)d_n=0$. Hence $J(y_n+tv)d_n=0$ and continuity proves \eqref{tangent}. For $t=0$ it is immediate.
\end{proof}

\begin{prop}\label{reflection}
Suppose $PQ\ne QP$ and $\dim E\ge3$. Then $E$ admits an isometric reflection whose negative eigenspace is a line. It extends to such a reflection on $Y$.
\end{prop}
\begin{proof}
Take $v$ as in Lemma~\ref{overlap} and put $L=E\cap\ker J(v)$. On a differentiable curve $y(s)$ of constant positive norm in $L$, its derivative $d=y'(s)$ satisfies $J(v)d=J(y(s))d=0$. By \eqref{tangent}, $\tfrac12\|y(s)+tv\|^2$ has zero derivative for every fixed $t$. Spheres of positive radius in $L$ are connected by piecewise differentiable paths. Indeed, normalize line segments joining nonantipodal points, using a third point for antipodes since $\dim L\ge2$. Hence $\|y+tv\|=\|-y+tv\|=\|y-tv\|$ for all $y\in L$. This is precisely the required reflection on $E=L\oplus\R v$. Extend it by the identity on $\ker P$ using \eqref{radial}.
\end{proof}

If $Y$ is transitive, conjugation gives such a reflection for every prescribed negative eigenline. In any two-dimensional subspace, a reflection with negative eigenline in that subspace preserves it, since the difference from the identity has range in the line. Average an inner product over the compact isometry group of the plane. For this inner product the group contains all orthogonal reflections, so the given norm is constant on the Euclidean unit circle. The parallelogram identity holds on every plane.
\section{Excluding a commuting family}\label{comm}

Return to the diagonal projection $P$ on $Y=X^\U$. Suppose that $P$ commutes with every member of
\[
        \mathcal P=\{T^{-1}PT:T\in\Iso(Y)\}.
\]
Conjugation shows that the whole family commutes. In particular every member preserves $E$. Fix $x\in S_E$. We will construct isometric involutions $S_n$ of $E$ such that $S_nx\rightharpoonup x/2$. Only the weak convergence on this single vector is needed.

\begin{lem}\label{split}
There is $0<\gamma<1$ such that, for each $m\ge0$, there exist $2^m$ projections $D_i$ on $Y$ preserving $E$, with
\[
 \sum_i D_i=I,\quad D_iD_j=0\ (i\ne j),\qquad \|D_ix\|\le\gamma^m.
\]
Every $\sum_i\sigma_iD_i$, $\sigma_i\in\{-1,1\}$, is an isometric involution.
\end{lem}
\begin{proof}
Take $e\in S_E$ and $w\in S_{\ker P}$. Then $\|e+w\|=\|e-w\|>1$ by strict convexity at their midpoint $e$. Set $\gamma=1/\|e+w\|$. For any $u\ne0$, transitivity supplies $T$ taking $u/\|u\|$ to $\gamma(e+w)$. For $Q=T^{-1}PT$ we have
\[
       \|Qu\|=\|(I-Q)u\|=\gamma\|u\| .
\]
Start with $D=I$. At each stage split every current $D$ into $DQ$ and $D(I-Q)$, using this choice of $Q$ for $u=Dx$. The projections used in different pieces may differ. All commute, so disjointness and the sum are preserved.

To check independent sign changes, assume inductively that $I-2D$ is an isometry. It preserves $\ran Q$ by commutation. Its restriction there extends isometrically by the identity on $\ker Q$ by \eqref{radial} for $Q$. This extension is $I-2DQ$. The product $(I-2D)(I-2DQ)=I-2D(I-Q)$ gives the other sign change. The starting sign is $-I$. Composing the final sign changes proves the assertion.
\end{proof}

\begin{lem}\label{bias}
Under the commutation assumption there are isometric involutions $S_n$ of $E$ with $S_nx\rightharpoonup x/2$.
\end{lem}
\begin{proof}
Choose $(f_j)_{j\ge1}$ dense in $S_{E^*}$. For a given $n$ choose $m$ with $n\gamma^m\le n^{-2}$. Apply Lemma~\ref{split}. Since the signs may be chosen independently, $\sum_i|f_j(D_ix)|\le1$. Give each independent sign $\sigma_i$ probability $3/4$ of being $1$, so that its mean is $1/2$. Writing $S=\sum_i\sigma_iD_i|_E$ gives
\[
 \bbE\sum_{j=1}^n|f_j(Sx-x/2)|^2
  =\tfrac34\sum_{j=1}^n\sum_i |f_j(D_ix)|^2
  \le\tfrac34 n\gamma^m\le n^{-2}.
\]
Choose a realization $S_n$ with sum at most $n^{-2}$. The density of the sequence and $\|S_nx\|=1$ give the claimed convergence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Apply the reduction in Section~\ref{prelim}. In the commuting case let $S$ be the isometric involution of $Y$ induced coordinatewise by the $S_n$ of Lemma~\ref{bias}. By the definition of the diagonal projection, $PSx=x/2$. The conjugate $Q=SPS$ commutes with $P$. Thus $PQ$ is a projection. But
\[
                       PQx=PSPSx=x/4,
\]
which is impossible for a projection and a nonzero $x$. Therefore some conjugate fails to commute with $P$. Proposition~\ref{reflection} and transitivity give the parallelogram identity on $Y$, hence on $X$. Polarization completes the proof.
\end{proof}

\subsection*{Scope of the result}
The assumption \eqref{M} concerns the almost transitive norm itself. For instance, in $L_4[0,1]$ let $r_n(t)=(-1)^{\lfloor 2^nt\rfloor}$. This sequence is weakly null by testing against dyadic step functions and using density. For $u=1$ and $v=2^{1/4}\mathbf1_{[0,1/2]}$, the norms are equal but for $n\ge2$,
\[
       \|u+r_n\|_4^4=8,\qquad \|v+r_n\|_4^4=2+3\sqrt2 .
\]
Thus even a reflexive almost transitive norm can fail \eqref{M}. Conversely, on a Schur space every weakly null sequence tends to zero in norm, so \eqref{M} holds automatically. The remaining case of Question 5.13 concerns spaces containing $\ell_1$. The general rotations problem does not assume \eqref{M}.
\section*{Use of artificial intelligence}
The author selected the problem, suggested research directions and requested verification. OpenAI Codex developed the mathematical argument, drafted the manuscript, searched the literature, wrote the Lean code and conducted the internal checks.

\section*{Formalization}
The separate Lean 4.33.1 file \texttt{MazurRotation.lean} proves Theorem~\ref{main} and Corollaries~\ref{noone} and~\ref{ideal}. It uses finite-sum lower estimates to express the exclusion of $\ell_1$ and the annihilator definition of an $M$-ideal. For Corollary~\ref{ideal} the code derives the required dual separability directly. The three proofs use only the standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.


\begin{thebibliography}{99}
\bibitem{CS}
F. Cabello S\'anchez,
\emph{Maximal symmetric norms on Banach spaces},
Math. Proc. R. Ir. Acad. \textbf{98A} (1998), 121--130.

\bibitem{CFR}
F. Cabello S\'anchez, V. Ferenczi and B. Randrianantoanina,
\href{https://doi.org/10.1007/s40863-021-00234-3}{\emph{On Mazur rotations problem and its multidimensional versions}},
S\~ao Paulo J. Math. Sci. \textbf{16} (2022), 406--458.
Numbering as in \href{https://arxiv.org/abs/2012.08344v2}{arXiv:2012.08344v2}.

\bibitem{DR}
S. J. Dilworth and B. Randrianantoanina,
\href{https://arxiv.org/abs/1310.7139}{\emph{On an isomorphic Banach--Mazur rotation problem and maximal norms in Banach spaces}},
J. Funct. Anal. \textbf{268} (2015), 1587--1611.

\bibitem{HWW}
P. Harmand, D. Werner and W. Werner,
\emph{$M$-ideals in Banach Spaces and Banach Algebras},
Lecture Notes in Math. \textbf{1547}, Springer, Berlin, 1993, \href{https://page.mi.fu-berlin.de/werner99/mbuch/buch6.pdf}{Chapter VI}.

\bibitem{Hu}
T. B. Hughes,
\href{https://hexagonmath.org/2612.00618v1}{\emph{Microtransitive Banach spaces are Hilbert spaces}},
Hexagon 2612.00618v1 (2026).

\bibitem{K}
N. J. Kalton,
\emph{$M$-ideals of compact operators},
Illinois J. Math. \textbf{37} (1993), 147--169.

\bibitem{KW}
N. J. Kalton and D. Werner,
\href{https://arxiv.org/abs/math/9310216}{\emph{Property (M), $M$-ideals, and almost isometric structure of Banach spaces}},
J. Reine Angew. Math. \textbf{461} (1995), 137--178.
Numbering as in the linked preprint.

\bibitem{Ra}
B. Randrianantoanina,
\href{https://doi.org/10.1017/S001708950201011X}{\emph{A note on the Banach--Mazur problem}},
Glasg. Math. J. \textbf{44} (2002), 159--165.

\bibitem{R}
H. P. Rosenthal,
\href{https://msp.org/pjm/1986/124-2/pjm-v124-n2-p11-s.pdf}{\emph{Functional Hilbertian sums}},
Pacific J. Math. \textbf{124} (1986), 417--467.

\bibitem{SZ}
A. Skorik and M. Zaidenberg,
\href{https://arxiv.org/abs/math/9512204}{\emph{On isometric reflexions in Banach spaces}},
Mat. Fiz. Anal. Geom. \textbf{4} (1997), 212--247.

\bibitem{Yu1}
Y. Yu,
\href{https://doi.org/10.5281/zenodo.24713298}{\emph{A fixed-$m$ quadratic-form criterion for the almost transitive Mazur rotation problem (arXiv:math/0110202)}}, Zenodo (2026).

\bibitem{Yu2}
Y. Yu,
\href{https://doi.org/10.5281/zenodo.24728909}{\emph{The Mazur rotation problem (arXiv:math/0110202): A bounded-overlap criterion for Euclidean norms}}, Zenodo (2026).

\bibitem{Yu3}
Y. Yu,
\href{https://doi.org/10.5281/zenodo.24752506}{\emph{The Mazur rotation problem (arXiv:math/0110202): A bounded-overlap criterion for Hilbert norms}}, Zenodo (2026).
\end{thebibliography}
\end{document}